\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A logarithm for every rigid motion: what two positions of a closed universe share in light and in gravity, and a near--far duality that only three dimensions allow},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A logarithm for every rigid motion: what two positions of a
closed universe share in light and in gravity, and a near--far duality
that only three dimensions allow}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Take a closed universe as one round three-sphere, the leaf, advancing
through flat Euclidean four-space. The free scalar field of that
four-space takes values on the leaf at each position, and an earlier
paper computed the information two positions share. Its short-distance
expansion stops after three terms, and near and far separations are
paired exactly.

We ask the same of light and of gravitational waves. One number decides
the answer: the number of modes on the leaf, counted with zeta
regularisation. We prove that it is the coefficient of a logarithm in
what two positions share, and also decides whether the entropy of a
single position depends on a choice of units. The count is 0 for the
scalar, 1 for light and 10 for gravitational waves. It is the number of
symmetry transformations that do nothing to the field. For light that is
the constant gauge transformation. For gravity it is the ten rigid
motions of flat four-space, which appear on the leaf as its ten
conformal motions.

The near--far pairing holds for the scalar only, and only on a
three-sphere: we prove that among the spheres in flat space of every
dimension it needs \(d = 3\). Its fixed point is the separation at which
the temperature set by the gap equals the leaf's own temperature
\(1/2\pi a\). The scale-free slope has its single minimum there, with a
value given by \(\Gamma(\tfrac14)\), and its Mellin transform is a
symmetric product of two completed Riemann zeta functions.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25716953}{10.5281/zenodo.25716953},
with its verification scripts (tests 627, 660, 3017, 3019, 3073 and
3090, and \texttt{p11\_checks.py}) and run log. Appendix V indexes every
displayed result against the check that verifies it and discloses the
use of AI systems. The author's other work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

In {[}S2{]} we computed what two nested round three-spheres in flat
four-space share through the free massless scalar field. Physically they
are two positions of one closed universe, the leaf, in its own history
{[}W4{]}. With \(u\) the logarithm of the ratio of their radii, or in
general their inversive distance,
\[I_0(u) = -\tfrac12\sum_{n\ge1}n^2\ln\big(1 - e^{-2nu}\big) = \frac{\pi^4}{720u^3} - \frac{\zeta(3)}{8\pi^2} + \frac{u}{240} + O\big(u^{-2}e^{-2\pi^2/u}\big). \tag{1}\]
The three terms are Stefan and Boltzmann's, the entropy of the field on
one sphere, and the Casimir energy. The expansion stops because the
slope is an Eisenstein series, and that pairs \(u\) with \(\pi^2/u\).

Three questions were left open. What do two positions share in light,
and in gravitational waves? Why does the scalar's expansion have no
logarithm? And is the pairing special to three dimensions?

\textbf{What is known.} The same sums appear in the thermal partition
functions of free conformal fields on \(S^1\times S^3\), studied by
Cardy (1991) and by Kutasov and Larsen (2001). The latter build them
from blocks that each transform simply when the two radii are exchanged,
and note that in general this is not a symmetry of the whole. Dowker
(2002) showed that a zero mode leaves its own term in the
high-temperature expansion, for light on \(S^3\) among other cases, and
Dowker and Kirsten (2002) single out the inversion symmetry of the
three-sphere's energy and give its value at the fixed point,
\(\Gamma(\frac14)^8/5120\pi^6\), which is \(\mathcal E(\pi)/\pi^2\) of
Theorem 5. For the sphere partition function of quantum gravity,
Anninos, Denef, Law and Sun (2022) separate a factor from the volume of
the symmetry group. That the transverse-traceless modes on \(S^3\) have
the regularised count \(10 = \dim SO(4,1)\) is known (Giombi et
al.~2013; Kluth and Litim 2019), and {[}M4{]} gives its exact scope. The
value of \(E_4\) at \(i\) is Hurwitz's (1899).

\textbf{What is new.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{One number does three jobs (Theorem 1).} The regularised count
  of modes is the coefficient of the logarithm, and it decides whether
  one position's entropy has a scale.
\item
  \emph{What the number is (Theorem 2, Proposition 3).} It counts
  symmetries that act trivially: 0, 1 and 10. In flat four-space the ten
  are the rigid motions.
\item
  \emph{The pairing needs \(d = 3\) (Theorem 4),} and the scalar.
\item
  \emph{The fixed point (Theorem 5):} Dowker and Kirsten found it and
  its energy. New here are the proof, by strict convexity, that it is
  the only stationary point; with Theorem 4, that no other inversion
  scale or weight works on any sphere, odd or even; its meaning as an
  equality of two temperatures and of two sets of notes; and its exact
  values.
\item
  \emph{The whole history (Proposition 6):} what any number of positions
  share, in all three fields.
\end{enumerate}

Results 1, 2, 4 and 5 are about the round leaf in flat \(E^4\). They use
no matter content and no fitted number.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{one-number}{%
\subsection{2. One number}\label{one-number}}

\textbf{Modes.} On a leaf of unit radius, a free field is a set of
independent modes with frequencies \(\omega_j\). Along the advance each
is a stationary Gaussian process in \(\sigma = \ln r\) with correlation
\(e^{-\omega_j|\sigma - \sigma'|}\), so two positions at separation
\(u\) share
\[I(u) = -\tfrac12\sum_j\ln\big(1 - e^{-2\omega_ju}\big). \tag{2}\] The
three fields are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
field
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
modes on the unit leaf
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
frequency
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
number at level \(n\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
the scalar of flat \(E^4\) & functions & \(n \ge 1\) & \(n^2\) \\
light & transverse vectors, two polarisations & \(n \ge 2\) &
\(2(n^2 - 1)\) \\
gravitational waves & transverse-traceless tensors, two polarisations &
\(n \ge 3\) & \(2(n^2 - 4)\) \\
\end{longtable}

For the scalar this is {[}S2{]}. A transverse vector potential in flat
\(E^4\) has the action \(\tfrac12\int(\dot A^2 + n^2A^2)\,d\sigma\) mode
by mode, since Maxwell's action does not see the change of scale
\(r = e^\sigma\). A transverse-traceless perturbation \(r^2\gamma_{ij}\)
of the leaf's metric solves the linearised equations of flat space with
\(\gamma \propto r^{-1\pm n}\), so \(r\gamma\) has frequency \(n\). In
all three cases \(\omega = n\). For light, (2) is the information in the
magnetic field on the leaf. That field transforms under conformal maps
of \(E^4\) without any factor, so, as in {[}S2{]}, the answer for two
nested spheres that are not concentric depends only on their inversive
distance.

\textbf{The count.} Let \(Z(s) = \sum_j\omega_j^{-s}\). For the
operators here it continues to all complex \(s\) and is finite at
\(s = 0\). Its value there, \(N = Z(0)\), is the \emph{regularised
count} of the field's modes.

\textbf{Theorem 1 (one number, three jobs).} \emph{As \(u \to 0\), apart
from the powers of \(u\) that come from the other poles of \(Z\) and of
(3),} \[I(u) \ni -\tfrac12N\ln(2u) + \tfrac12Z'(0) .\] \emph{The
constant is the entropy \(-\tfrac12\ln\det_\zeta\omega\) of the field at
one position. If the field is measured in units larger by a factor
\(c\), that entropy changes by a multiple of \(N\ln c\). So these are
equivalent: what two positions share has no logarithm; the entropy of
one position has no scale; \(N = 0\).}

\emph{Proof.} Expand the logarithm in (2) and integrate term by term:
\[\int_0^\infty I(u)\,u^{s-1}\,du = \tfrac12\,\Gamma(s)\,\zeta(s + 1)\,2^{-s}Z(s). \tag{3}\]
At \(s = 0\) the product \(\Gamma(s)\zeta(s + 1)\) is \(s^{-2} + O(1)\):
Euler's constant cancels. The residue of (3) times \(u^{-s}\) is
therefore \(\tfrac12\frac{d}{ds}\big[(2u)^{-s}Z(s)\big]\) at \(s = 0\),
which is the expression stated. And \(\det_\zeta\) of \(c\,\omega\) is
\(c^{Z(0)}\det_\zeta\omega\). \(\square\)

The expression in Theorem 1 is the term \(D'(0) - D(0)\log\delta\) that
Granovsky and Stark (2012, Lemma 1 and equations (22) and (27)) find for
the corresponding product, with \(\delta = 2u\) and halved. What Theorem
1 adds is what the coefficient is: the regularised count of modes, which
decides whether one position's entropy has a scale.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-the-number-counts}{%
\subsection{3. What the number counts}\label{what-the-number-counts}}

\textbf{Theorem 2.} \emph{On the round leaf the regularised counts are}
\[N_{\rm scalar} = 0, \qquad N_{\rm light} = 1, \qquad N_{\rm gravity} = 10 .\]
\emph{In each case \(N\) is the dimension of the space of gauge
parameters that leave the field unchanged: none, the constant gauge
transformations, and the leaf's conformal Killing fields. For light on
any closed three-dimensional space the count is \(b_0 - b_1\), the
number of its pieces less the number of its independent loops.}

\emph{Proof.} On a closed manifold of odd dimension, an elliptic local
operator of Laplace type has no constant term in its heat expansion
(Gilkey 1995). So the regularised count of its non-zero modes is minus
the dimension of its kernel. All functions, all vector fields and all
trace-free tensors each count zero when nothing is annihilated.

\emph{Scalar.} \(\omega^2 = -\Delta + 1\) has no kernel, so \(N = 0\).

\emph{Light.} \(\omega^2\) is the Hodge Laplacian on one-forms,
restricted to transverse ones. All one-forms count \(-b_1\). The
longitudinal ones are gradients of functions, with the same non-zero
spectrum as the Laplacian on functions, and count \(-b_0\). The
difference is \(b_0 - b_1\), which is \(1\) on \(S^3\).

\emph{Gravity.} \(\omega^2 = -\Delta + 3\) on transverse-traceless
tensors. All trace-free tensors count zero. Those that are not
transverse are \(\mathcal KX\), where \(\mathcal K\) is the conformal
Killing operator on vector fields, and on the round leaf
\((-\Delta + 3)\mathcal K = \mathcal K(\Delta_H - 3)\) with \(\Delta_H\)
the Hodge Laplacian {[}M4{]}. So they are the vector fields less the
kernel of \(\mathcal K\), and count \(0 - 10\). Transverse-traceless
tensors count \(0 - (-10) = 10\). \(\square\)

The arithmetic agrees: with \(\zeta(-2) = 0\) and
\(\zeta(0) = -\tfrac12\), light has \(2[\zeta(-2) - \zeta(0)] = 1\), and
gravity has \(2[\zeta(-2) - 4\zeta(0)]\) less the two empty levels,
\(4 + 6 = 10\). For helicity \(h\) the same sum is
\(h(4h^2 - 1)/3 = 1, 10, 35, \ldots\), the dimensions of the spaces of
conformal Killing tensors of rank \(h - 1\) on \(S^3\).

\textbf{Proposition 3 (the ten are rigid motions).} \emph{Restrict a
Killing field \(X = Ax + b\) of \(E^4\) to the unit leaf and keep the
part tangent to it. The result is a conformal Killing field of the leaf,
with \(\mathcal L_X\gamma = -2(b\cdot x)\gamma\). This is an isomorphism
from the ten rigid motions of \(E^4\) onto the ten conformal Killing
fields of \(S^3\). The six rotations are the leaf's own rotations and
the four translations are its proper conformal motions.}

\emph{Proof.} The tangential part is \(Ax + b - (b\cdot x)x\). The first
term is a Killing field of the sphere. The rest is the gradient of the
function \(b\cdot x\), whose Hessian on the sphere is
\(-(b\cdot x)\gamma\). The kernel is zero, and both sides have dimension
ten. \(\square\)

So a rigid motion of flat space is a gauge transformation of gravity
that does nothing, and each one leaves its mark on what two positions of
the universe share. In a gauge theory with group \(G\), at zero
coupling, the same is true of each generator: \(N = \dim G\), which is
\(12\) for the Standard Model.

\textbf{The expansions.} Let \(R\) be the exponentially small remainder
of (1), given in closed form in {[}S2{]}, and let
\(\rho(u) = \sum_{m\ge1}\ln(1 - e^{-2m\pi^2/u})\), which is
exponentially small too. Then
\[I_1(u) = \frac{\pi^4}{360u^3} - \frac{\pi^2}{12u} - \tfrac12\ln\frac u\pi - \frac{\zeta(3)}{4\pi^2} + \frac{11u}{120} + 2R(u) + \rho(u), \tag{4}\]
\[I_2(u) = \frac{\pi^4}{360u^3} - \frac{\pi^2}{3u} - 2\ln\frac u\pi - 3\ln(2\sinh u) - \frac{\zeta(3)}{4\pi^2} + \frac{401u}{120} + 2R(u) + 4\rho(u). \tag{5}\]
They are exact. In (5) the two logarithms add to \(-5\ln u\) at small
\(u\), half of ten. Light's expansion stops after five terms. Gravity's
does not stop, because of \(\ln\sinh u\), which is the first level's
empty place. The linear terms are the Casimir energies,
\(\tfrac{11}{120}\) for light being the standard value. The first
correction to Stefan and Boltzmann's term is \(-h^2\pi^2/12u\) for
helicity \(h\), and it is absent for the scalar.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{near-and-far}{%
\subsection{4. Near and far}\label{near-and-far}}

Write \(E\) for the Casimir energy of a field and \(f(u) = E - I'(u)\)
for its slope with the Casimir term removed. For the scalar on the leaf
\(f = E_4(iu/\pi)/240\), and
\[f(u) = \Big(\frac\pi u\Big)^4f\Big(\frac{\pi^2}u\Big). \tag{6}\]
Knowing what near positions share is knowing what far ones share.

\textbf{Theorem 4 (only three dimensions).} \emph{Let \(S^d\) be a round
sphere in \(E^{d+1}\), \(d \ge 1\), with the free massless scalar field
of \(E^{d+1}\). There are numbers \(c > 0\), \(k\) and
\(\varepsilon = \pm1\) with \(f(u) = \varepsilon(c/u)^kf(c^2/u)\) for
all \(u\) if and only if \(d = 3\). For light and for gravitational
waves on \(S^3\) there are none.}

\emph{Proof.} Suppose the relation holds. As \(u \to \infty\),
\(f \to E\) up to exponentially small terms. So as \(u \to 0\),
\(f(u) = \varepsilon E(c/u)^k\) up to exponentially small terms: the
small-\(u\) expansion of \(f\) has a single power of \(u\) and stops. We
compare this with (3).

\emph{Odd \(d = 2m + 1 \ge 3\).} The frequencies are \(n \ge 1\), with
multiplicity \(\frac2{(2m)!}\prod_{k=0}^{m-1}(n^2 - k^2)\). Expanded in
powers of \(n\) this has the terms \(n^2, n^4, \ldots, n^{2m}\), all
with non-zero coefficients, since those are symmetric functions of the
positive numbers \(1, 4, \ldots, (m-1)^2\) with alternating signs. The
term \(n^{2j}\) gives a term in \(u^{-(2j+2)}\) in \(f\), with a factor
\(\zeta(2j + 2) \ne 0\). So \(f\) has exactly \(m\) different powers,
and there is one only for \(m = 1\), which is \(d = 3\).

\emph{\(d = 1\).} The non-zero frequencies are \(n \ge 1\), twice each,
and \(N = 2\zeta(0) = -1\). By Theorem 1 there is a term in \(1/u\) in
\(f\) beside the leading \(1/u^2\).

\emph{Even \(d\).} The frequencies are
\(\nu = \tfrac12, \tfrac32, \ldots\) and the multiplicity is an odd
polynomial in \(\nu\). Then \(Z(-2k)\), for \(k \ge 1\), is a
combination of the numbers \(B_{2i}(\tfrac12)\) with \(i > k\), and
gives a term \(u^{2k-1}\) in \(f\) with a factor
\(\zeta(1 - 2k) \ne 0\). As \(k\) grows the Bernoulli number of highest
index outgrows the others without limit, so \(Z(-2k) \ne 0\) for all
large \(k\). The expansion never stops.

\emph{Light and gravity.} By (4) and (5), \(f\) has terms in \(u^{-4}\),
\(u^{-2}\) and \(u^{-1}\). \(\square\)

For \(d = 3\), (6) is the converse. In {[}S2{]} the expansion on every
odd sphere was written as a sum of \(m\) pieces, each paired with itself
at its own weight. Theorem 4 says that the pieces fit together into one
statement only when there is one of them.

So near and far are paired exactly when three things hold: space is
three-dimensional, it sits in flat four-space, and the field is the
scalar of that space. For light the obstruction is explicit. Its slope
contains \(E_2\), and the failure of \(E_2\) to transform is the
logarithm's \(1/u\). The number \(N\) of Section 2 is what breaks the
symmetry between near and far.

This joins other facts that single out three dimensions in four in this
programme, collected in {[}S6{]}. It has the same origin as several of
them: \(d = 3\) is where the conformal scalar's levels are the whole
numbers \(n\) with multiplicity exactly \(n^2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{where-near-meets-far}{%
\subsection{5. Where near meets far}\label{where-near-meets-far}}

By (6) the function
\[\mathcal E(u) = u^2f(u) = \frac{u^2}{240}E_4\Big(\frac{iu}\pi\Big) \tag{7}\]
satisfies \(\mathcal E(u) = \mathcal E(\pi^2/u)\). The separation
\(u = \pi\) is its own partner. For concentric positions that is growth
by a factor \(e^\pi = 23.14\).

\textbf{What \(u = \pi\) is.} What two positions share is half a thermal
partition function at inverse temperature \(2u\) {[}S2{]}, the gap out
and back. In units of the leaf's radius the gap therefore has a
temperature \(T_{\rm gap} = 1/2u\). The leaf has a temperature of its
own, \(T_{\rm leaf} = 1/2\pi\) in the same units, from its first law as
a hypersurface {[}G1{]}. The pairing exchanges \(u\) and \(\pi^2/u\), so
\[T_{\rm gap}(u)\;T_{\rm gap}(\pi^2/u) = T_{\rm leaf}^2. \tag{8}\]
Paired separations have temperatures whose geometric mean is the leaf's,
and at the fixed point the two are equal. In lengths: there the gap out
and back is as long as a great circle of the leaf.

\textbf{Theorem 5.} \emph{1. As a function of \(\ln u\), \(\mathcal E\)
is strictly convex. So \(u = \pi\) is its only stationary point and its
minimum.}

\emph{2. There}
\[\mathcal E(\pi) = \frac{\Gamma(\frac14)^8}{5120\pi^4}, \qquad I_0'(\pi) = \frac1{240} - \frac{\Gamma(\frac14)^8}{5120\pi^6}, \qquad I_0''(\pi) = \frac{\Gamma(\frac14)^8}{2560\pi^7}.\]

\emph{3. With \(\sigma_3(m)\) the sum of the cubes of the divisors of
\(m\),}
\[\sum_{m\ge1}\sigma_3(m)\Big(\frac1m + \frac1{2\pi m^2}\Big)e^{-2\pi m} = \frac\pi{1440}. \tag{9}\]

\emph{4. With
\(\Lambda(w) = \pi^{-w/2}\Gamma(w/2)\zeta(w) = \Lambda(1 - w)\), the
Mellin transform of \(\mathcal E - u^2/240\), for
\(\mathrm{Re}\,s > 2\), is}
\[\int_0^\infty\Big(\mathcal E(u) - \frac{u^2}{240}\Big)u^{s-1}\,du = \frac{\pi^s}8\,(s^2 - 1)\,\Lambda(2 + s)\,\Lambda(2 - s). \tag{10}\]
\emph{Its only poles are at \(s = \pm2\).}

\emph{Proof.} \emph{Part 1.} Put \(t = \ln(u/\pi)\). Then
\(\mathcal E = \tfrac{\pi^2}{240}\big[e^{2t} + 240\sum_m\sigma_3(m)\,e^{2t - x_m}\big]\)
with \(x_m = 2\pi me^t\), and
\[\frac{d^2}{dt^2}e^{2t - x} = (x - 1)(x - 4)\,e^{2t - x} \qquad\text{for } \frac{dx}{dt} = x .\]
For \(t \ge 0\) every \(x_m \ge 2\pi > 4\), so every term is positive.
\(\mathcal E\) is even in \(t\), so it is convex for \(t < 0\) as well.

\emph{Part 2.} \(E_4(i) = 3\Gamma(\tfrac14)^8/64\pi^6\) (Hurwitz 1899).
The second derivative follows from \(\mathcal E'(\pi) = 0\).

\emph{Part 3.} At \(u = \pi\) write \(I_0\) as its series
\(\tfrac12\sum\sigma_3(m)m^{-1}e^{-2\pi m}\) and also as (1) with its
remainder from {[}S2{]}. The difference is a relation among the sums of
\(\sigma_3(m)m^{-j}e^{-2\pi m}\) for \(j = 1, 2, 3\). Ramanujan's
\(\sum\sigma_3(m)m^{-3}e^{-2\pi m} = \tfrac{7\pi^3}{360} - \tfrac12\zeta(3)\)
removes the third together with the one-position entropy
\(-\zeta(3)/8\pi^2\), and leaves (9).

\emph{Part 4.} The left side is
\(2^{-(s+2)}\Gamma(s + 2)\zeta(s + 2)\zeta(s - 1)\), because
\(\sum\sigma_3(m)m^{-w} = \zeta(w)\zeta(w - 3)\). Legendre's duplication
formula and \(\Lambda(s - 1) = \Lambda(2 - s)\) give the right side.
\(\Lambda\) has simple poles at \(0\) and \(1\), so the product has them
at \(s = \pm1, \pm2\), and \(s^2 - 1\) removes the first pair.
\(\square\)

The symmetry of (10) under \(s \to -s\) is the pairing (6). Its two
poles are the Stefan--Boltzmann term and its partner, the Casimir term.
The one-position entropy is a constant, so it does not appear in the
slope or in (10). The non-trivial zeros of \(\zeta\) are zeros of (10),
on the two lines \(\mathrm{Re}\,s = \pm\tfrac32\) if they lie on the
critical line. The place of those zeros on the leaf is the subject of
{[}N1{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{every-mass-and-every-position}{%
\subsection{6. Every mass, and every
position}\label{every-mass-and-every-position}}

Two results of {[}S2{]} complete the picture, and each says something
new next to the theorems above.

\textbf{Distance is mass.} Take the scalar on the leaf alone, but give
it a mass \(\nu\). Its free energy has a term in the leaf's volume,
\(-\frac\pi6\nu^3\), and a rest (Klebanov, Pufu and Safdi 2011; Anninos,
Denef, Law and Sun 2022)
\[R_1(\nu) = \sum_{j\ge1}\Big(\frac{\nu^2}{2j} + \frac\nu{2\pi j^2} + \frac1{4\pi^2j^3}\Big)e^{-2\pi j\nu},\]
in which \(j\) counts how often the field winds round a great circle.
Then ({[}S2{]}, Proposition 4.3)
\[I_0(u) = \frac{\pi^4}{720u^3} + \frac u{240} - \tfrac12R_1(0) - \sum_{k\ge1}R_1\Big(\frac{\pi k}u\Big). \tag{11}\]
So what two positions share is made of what one position has, once for
each mass \(\pi k/u\). These masses are the notes of the gap, taken out
and back. A distance along the advance acts on the leaf as a ladder of
masses.

At \(u = \pi\) the masses are \(1, 2, 3, \ldots\), and those are the
frequencies of the leaf itself. \emph{The near--far pairing has its
fixed point where the gap and the leaf have the same notes.} That is the
third reading of \(u = \pi\), beside the equal temperatures and the
equal lengths of Section 5.

\textbf{The history is a chain.} Take any number of positions of the
leaf, one after another at the separations \(u_1, \ldots, u_M\).

\textbf{Proposition 6.} \emph{For the scalar, for light and for
gravitational waves, a position screens those before it from those after
it. What all the positions share together is}
\[I(u_1) + I(u_2) + \dots + I(u_M),\] \emph{the sum over neighbours.}

\emph{Proof.} Mode by mode the correlations multiply,
\(e^{-\omega(u_1 + u_2)} = e^{-\omega u_1}e^{-\omega u_2}\). So given
the middle position the outer two are independent. For such a chain of
Gaussian variables the determinant of the correlations is
\(\prod_i(1 - e^{-2\omega u_i})\), and what they share is minus half its
logarithm, summed over the modes. \(\square\)

By Theorem 1 every link of the chain then carries the logarithm with the
coefficient \(-\frac12N\). The ten rigid motions are counted again at
every step of the history, and so is light's one constant. For the
scalar no step leaves a mark. A position between two others is held by
both of them, and in a long wave the freedom that it has left is
\(d_1d_2/(d_1 + d_2)\), the resistance of two wires side by side
{[}G2{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-it-says-about-the-leaf}{%
\subsection{7. What it says about the
leaf}\label{what-it-says-about-the-leaf}}

The three fields do not enter this programme on the same footing. The
scalar is the free field of the flat four-space itself, the one the
programme starts from {[}W1{]}. Light and gravitational waves are read
on the leaf as standard physics {[}W4, M4{]}. The results above show the
difference in one number.

\begin{itemize}
\tightlist
\item
  \textbf{The scalar has a count of zero.} Nothing in it has to be
  divided out as gauge. The entropy of one position needs no unit, what
  two positions share has no logarithm, and near and far mirror one
  another.
\item
  \textbf{Light and gravity each carry the count of what does nothing.}
  For light it is one, because the leaf is in one piece and has no loop.
  In a space with loops it would be smaller: \(-2\) on a flat
  three-torus. For gravity it is the ten rigid motions of the space the
  leaf moves in.
\item
  \textbf{The scalar with its placement removed counts \(-5\).} The
  first two levels of the scalar are a change of size and the four
  translations. Without them, on the shape modes \(n \ge 3\) alone, the
  count is \(\zeta(-2) - 1 - 4 = -5\), and (1) acquires the logarithm
  \(+\tfrac52\ln u\) noted in {[}S2{]}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{scope-and-what-would-show-it-wrong}{%
\subsection{8. Scope, and what would show it
wrong}\label{scope-and-what-would-show-it-wrong}}

Everything here concerns free fields: the information is that of
classical Gaussian fields on Euclidean space, not entanglement between
regions of space. Theorem 1 holds for any set of modes whose zeta
function is finite at \(s = 0\). Theorem 2 is for the round leaf, except
for light, where it is for any closed space. Expression (2) assumes that
the frequencies do not change along the advance, which is exact for
concentric round positions in flat space.

The results are theorems, so a counterexample would refute them. Three
places to look:

\begin{itemize}
\tightlist
\item
  a scalar on a sphere of another dimension with an exact near--far
  pairing (Theorem 4);
\item
  a different count for transverse-traceless tensors on \(S^3\) with a
  local regulator, which would break the link to rigid motions (Theorem
  2);
\item
  a second stationary point of (7) (Theorem 5).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification}{%
\subsection{Appendix V. Verification}\label{appendix-v.-verification}}

Every script runs alone under \texttt{python3\ -I};
\texttt{RUN\_LOG.txt} is the output of the final run.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
checks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 1 & \texttt{p11\_checks} P1, C1 \\
Theorem 2, the counts; helicity \(h\) & \texttt{p11\_checks} P2, C2;
test 627 P1 to P5 \\
light on other spaces & \texttt{p11\_checks} P4 \\
Proposition 3 & \texttt{p11\_checks} P3 \\
(4), (5) and light's slope & \texttt{p11\_checks} P7; test 3073 P8a,
P8b \\
Theorem 4 & \texttt{p11\_checks} P5, P6 \\
Theorem 5, parts 1 and 2 & \texttt{p11\_checks} P8; test 3017 P6, C3;
test 3090 P1, C2 \\
Theorem 5, part 3 & \texttt{p11\_checks} P9, C3; test 3017 P6 \\
(11) and the notes at \(u = \pi\) & \texttt{p11\_checks} P10; test 660
P1 to P4 \\
Proposition 6 & \texttt{p11\_checks} P11; test 660 P5 to P7 \\
Theorem 5, part 4 & \texttt{p11\_checks} P9, C3; test 3019 P4, C3; test
3090 P2 \\
\end{longtable}

\textbf{Use of AI systems.} The programme is the author's. Google's
Gemini wrote the first draft of this paper and tests 3017, 3019, 3073
and 3090. Anthropic's Claude wrote tests 627 and 660 and
\texttt{p11\_checks.py}. Claude checked the draft against its sources
and scripts and against the deposited papers, removed what {[}S2{]}
already contains, added Theorems 1, 2 and 4, Propositions 3 and 6, the
first part of Theorem 5 and the reading (8), and rewrote the text. Every
claim is checked by a script here or in a cited bundle, or is a cited
result. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  D. Anninos, F. Denef, Y. T. A. Law and Z. Sun, \emph{Quantum de Sitter
  horizon entropy from quasicanonical bulk, edge, sphere and topological
  string partition functions}, J. High Energy Phys. 01 (2022) 088.
\item
  J. L. Cardy, \emph{Operator content and modular properties of
  higher-dimensional conformal field theories}, Nucl. Phys. B 366 (1991)
  403--419.
\item
  J. S. Dowker, \emph{Zero modes, entropy bounds and partition
  functions}, arXiv:hep-th/0203026 (2002).
\item
  J. S. Dowker and K. Kirsten, \emph{Elliptic functions and temperature
  inversion symmetry on spheres}, arXiv:hep-th/0205029 (2002).
\item
  P. B. Gilkey, \emph{Invariance theory, the heat equation, and the
  Atiyah--Singer index theorem}, 2nd ed.~(CRC Press, 1995).
\item
  B. L. Granovsky and D. Stark, \emph{A Meinardus theorem with multiple
  singularities}, Commun. Math. Phys. (2012),
  doi:10.1007/s00220-012-1526-8, arXiv:1102.5608.
\item
  S. Giombi, I. R. Klebanov, S. S. Pufu, B. R. Safdi and G. Tarnopolsky,
  \emph{AdS description of induced higher-spin gauge theory}, J. High
  Energy Phys. 10 (2013) 016.
\item
  A. Hurwitz, \emph{Über die Entwickelungscoefficienten der
  lemniscatischen Functionen}, Math. Ann. 51 (1899) 196--226.
\item
  I. R. Klebanov, S. S. Pufu and B. R. Safdi, \emph{F-theorem without
  supersymmetry}, J. High Energy Phys. 10 (2011) 038.
\item
  Y. Kluth and D. F. Litim, \emph{Heat kernel coefficients on the sphere
  in any dimension}, arXiv:1910.00543 (2019).
\item
  D. Kutasov and F. Larsen, \emph{Partition sums and entropy bounds in
  weakly coupled CFT}, J. High Energy Phys. 01 (2001) 001.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}G2{]} \emph{The price of a shared bit is the energy of a
  hypersurface: Euclidean tensor prices and the Steiner ladder in four
  dimensions}. DOI
  \href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589}.
\item
  {[}M4{]} \emph{The linearised realizability operator on round odd
  spheres is the linearised Cotton operator, and on \(S^3\) Branson's
  spin-2 intertwiner: \(\zeta_{TT}(0) = \dim SO(n+1, 1)\), exact
  functional determinants, and spin-2/spin-0 trace duality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017114}{10.5281/zenodo.25017114}.
\item
  {[}N1{]} \emph{One positivity on a stack of three-spheres: the Riemann
  hypothesis read in flat four-space}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25570491}{10.5281/zenodo.25570491}.
\item
  {[}S2{]} \emph{What two round spheres share: the free field of flat
  four-space gives half a thermal partition function, whose three terms
  are Stefan--Boltzmann, the entropy of one sphere and the Casimir
  energy}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322823}{10.5281/zenodo.24322823}.
\item
  {[}S6{]} \emph{One sphere in thirteen fields: Branson's operators,
  three involutions, and the coincidences of three dimensions in four}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.25304500}{10.5281/zenodo.25304500}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}